\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs}
\usepackage[margin=1.2in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{tikz}
\hypersetup{pdftitle={Extreme Cycles of Luce and Mallows Permutations: Gumbel Laws and Local Geometry},pdfauthor={Adam Guetz}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\renewcommand{\Pr}{\mathbb P}
\newcommand{\F}{\mathcal F}
\newcommand{\one}{\mathbf 1}

\author{Adam Guetz}
\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status.}
\title[Extreme cycles of Luce and Mallows permutations]{Extreme Cycles of Luce and Mallows Permutations\\ Gumbel Laws and Local Geometry}
\date{December 19, 2026}
\newcommand{\dd}{\mathrm d}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\TV}{\mathrm{TV}}

\begin{document}
\begin{abstract}
How does a permutation make an unusually long cycle? We give a proof
candidate for the same limiting geometry in two models. For ordinary
Mallows we assume bulk endpoint estimates. For fast-first Luce we
assume a finite radius bound and a fixed-window sampling law. Each
model has its own spectral pole. The maximum probes a tail at
logarithmic distance, so replacing the pole by its limit can shift
the answer on the scale of the fluctuations. Keeping the exact pole
gives a Gumbel law as the spacing vanishes and the number of correlation
lengths diverges, without a restriction on their relative speeds.
An extreme cycle occupies
about $71.5\%$ of its span. Its cumulative profile has Brownian bridge
fluctuations. On the scale of one correlation length the density
instead has a nondegenerate diffusion law. For Luce we recover the
evolution of unfinished paths from completed samples by a stopped
exchange of exponential clocks and a finite moment inversion.
\end{abstract}
\maketitle
\section{What a long cycle looks like}
Take $q=e^{-h}$ and consider either of two laws on $S_n$.
Ordinary Mallows gives $\sigma$ probability proportional to
$q^{\mathrm{inv}(\sigma)}$. Fast-first Luce lists labels in increasing
order of independent exponential times of rates $q^i$, $1\le i\le n$.
A cycle has the same set of rows and labels, so inversion preserves its span and profile as well as its length. Put
\[
 c=\begin{cases}6/\pi^2&\text{Mallows},\\12/\pi^2&\text{Luce},\end{cases}
 \qquad a=ch^2,\qquad h\downarrow0,\qquad L=na\to\infty .
\]
Gladkich and Peled \cite{GP} identified the scale of cycles through
specified sites and developed the diagonal exposure underlying our Mallows
argument. He, M\"uller and Verstraaten \cite{HMV} study the counts
of cycles of fixed lengths at fixed Mallows parameter, including
an even--odd distinction above one. Here the parameter approaches
one from below and we follow lengths growing with the system.
A different sampling question matters. A cycle of
length $\ell$ is seen by $\ell$ sites, but contributes only once to
the maximum. Even a logarithmic factor in converting between these
counts would change the centering of the extreme law.

Write $j$ for the first positive zero of $J_0$, and put
\[
 \lambda=j^2/4,\quad F(x)=J_0(j\sqrt{1-x}),\quad
 N=\int_0^1 F^2,\quad Z=\int_0^1 F^2\,\frac{\dd x}x,\quad d=Z/N .
\]
\emph{Standing hypotheses.} We take as inputs from companion drafts
the Mallows bulk ranks, descent and replacement estimates of
\cite[Lemmas A.5, A.7 and A.8]{W}, and for Luce the finite exponential
tag-radius bound of \cite[Lemma 11.2]{C} and the fixed-box serial
law at distinct interior positions of \cite[Theorem 1.2]{FV}.
See Section~\ref{sec:fast} for Mallows and Sections~\ref{sec:probe} and~\ref{sec:finite} for Luce.
Each model needs only its own inputs. Neither reversed ordering is covered.

In each model use its own nonempty marked kernel $K(t)$ of Section~\ref{sec:square}.
For small $h$ put
\[
 g_h(t)=a^{-1}\log\rad K(t),\quad g_h(t_h)=0,\quad
 R=e^{at_h},\quad d_h=1/g'_h(t_h),
\]
using the first positive root. The height of a cycle of length $\ell$
is $t_h a\ell-\log L$. Replacing $t_h$ by its limit $\lambda$ shifts
a bounded height by $(\lambda/t_h-1)\log L+o(1)$.
Section~\ref{sec:cubic} illustrates this under an additional hypothesis.

For the variance let $W$ be bounded at
one and solve
\[
 ((1-x)W')'+\lambda W=(d-1/x)F,\qquad W(0)=0,\qquad
 V=-\frac2N\int_0^1(d-1/x)FW .
\]
Adding a multiple of $F$ leaves $V$ unchanged. Approximate values
are $d=1.39890$ and $V=0.08096$.

For each cycle write $y=a\ell$, $U$ for its mean label divided by $n$,
$S$ for maximum minus minimum label and $H$ for the empirical distribution
function of its labels measured from the minimum in units of $S$.
Interpolate on the site grid. The convention for a singleton is immaterial.

\begin{theorem}\label{th:main}
Under the standing hypotheses for the model in question,
we have $t_h\to\lambda$, $d_h\to d$ and $V>0$. Above any fixed lower
height the points
\[
 (U,\ t_h y-\log L)
\]
converge to a Poisson process on $[0,1]\times\mathbb R$ of intensity
$\dd u\,e^{-x}\dd x$. Attach to each point the marks
\[
 \left(\frac{aS-d_h y}{\sqrt y},\ \sqrt y(H(s)-s)_{0\le s\le1}\right).
\]
Their limiting law is independent across points and independent of
the point process. For a standard Brownian motion $B$ it is
\[
 \left(\sqrt V B(1),\ -\frac{\sqrt V}d(B(s)-sB(1))_{0\le s\le1}\right)
 \quad\text{in }\mathbb R\times C[0,1].
\]
In particular for the largest length $M_n$,
$\Pr\{M_n\log R-\log L\le x\}\to\exp(-e^{-x})$.
\end{theorem}

The two displayed Gaussian marks are independent. The second measures
fluctuations after stretching the cycle to fit its actual span.
Substituting $d$ for $d_h$ in the first would need a rate estimate.

\begin{theorem}\label{th:local}
Assume the standing hypotheses for the model in question.
Give each site from minimum to maximum width $a$. Paint its cell
one if occupied by the cycle and zero otherwise, extending by zero.
Let $C(t)$ be the integral of this painting over distance $t$ to
the right of a uniform spatial origin in the span. On each fixed
$[0,T]$, the law obtained by moving the origin in the one realized
cycle converges weakly in probability to the law of $\int_0^\cdot X_s\dd s$.
Here $X$ is stationary with density $F^2/(Zx)$ and generator
\[
 x(1-x)\partial^2+\left(-x+2x(1-x)F'/F\right)\partial .
\]
A uniform occupied origin replaces the initial density by $F^2/N$.
For a uniform spatial origin and every deterministic $w\to\infty$
with $w=o(\log L)$ the corresponding law of
\[
 (wt-d_h C(wt))/\sqrt w
\]
converges to that of $\sqrt{V/d}\,B(t)$. Each assertion holds
simultaneously above every fixed lower height, in maximum bounded
Lipschitz distance, with empty maximum zero.
\end{theorem}

Thus a spatial origin sees mean density $1/d$, whereas a label of
the cycle preferentially sees denser regions. The theorem concerns
integrals and makes no assertion about individual neighboring bits.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=8cm,y=.86cm,font=\footnotesize]
\foreach \y in {1,2,3,4} {\draw[gray!23] (0,\y)--(1,\y);\node[left] at (0,\y){\y};}
\draw (0,4)--(0,0)--(1,0);
\foreach \x in {0,0.25,0.5,0.75,1} \node[below] at (\x,0){\x};
\draw[very thick,teal!85!black] plot coordinates {(0.0000,0.00000)
(0.0125,0.01308)
(0.0250,0.02649)
(0.0375,0.04023)
(0.0500,0.05432)
(0.0625,0.06874)
(0.0750,0.08352)
(0.0875,0.09865)
(0.1000,0.11415)
(0.1125,0.13001)
(0.1250,0.14624)
(0.1375,0.16286)
(0.1500,0.17986)
(0.1625,0.19725)
(0.1750,0.21504)
(0.1875,0.23323)
(0.2000,0.25183)
(0.2125,0.27085)
(0.2250,0.29029)
(0.2375,0.31016)
(0.2500,0.33046)
(0.2625,0.35121)
(0.2750,0.37241)
(0.2875,0.39406)
(0.3000,0.41618)
(0.3125,0.43877)
(0.3250,0.46183)
(0.3375,0.48538)
(0.3500,0.50942)
(0.3625,0.53396)
(0.3750,0.55901)
(0.3875,0.58457)
(0.4000,0.61066)
(0.4125,0.63727)
(0.4250,0.66442)
(0.4375,0.69212)
(0.4500,0.72037)
(0.4625,0.74919)
(0.4750,0.77857)
(0.4875,0.80853)
(0.5000,0.83908)
(0.5125,0.87022)
(0.5250,0.90197)
(0.5375,0.93433)
(0.5500,0.96731)
(0.5625,1.00093)
(0.5750,1.03518)
(0.5875,1.07008)
(0.6000,1.10564)
(0.6125,1.14186)
(0.6250,1.17877)
(0.6375,1.21636)
(0.6500,1.25464)
(0.6625,1.29363)
(0.6750,1.33334)
(0.6875,1.37377)
(0.7000,1.41494)
(0.7125,1.45686)
(0.7250,1.49953)
(0.7375,1.54297)
(0.7500,1.58719)
(0.7625,1.63219)
(0.7750,1.67800)
(0.7875,1.72461)
(0.8000,1.77205)
(0.8125,1.82032)
(0.8250,1.86943)
(0.8375,1.91940)
(0.8500,1.97024)
(0.8625,2.02195)
(0.8750,2.07456)
(0.8875,2.12807)
(0.9000,2.18250)
(0.9125,2.23785)
(0.9250,2.29414)
(0.9375,2.35139)
(0.9500,2.40960)
(0.9625,2.46878)
(0.9750,2.52896)
(0.9875,2.59015)
(1.0000,2.65235)};
\draw[very thick,orange!90!black,dashed] plot coordinates {(0.0000,0.00000)
(0.0125,0.00023)
(0.0250,0.00093)
(0.0375,0.00211)
(0.0500,0.00380)
(0.0625,0.00601)
(0.0750,0.00876)
(0.0875,0.01208)
(0.1000,0.01597)
(0.1125,0.02046)
(0.1250,0.02557)
(0.1375,0.03133)
(0.1500,0.03774)
(0.1625,0.04484)
(0.1750,0.05264)
(0.1875,0.06117)
(0.2000,0.07046)
(0.2125,0.08051)
(0.2250,0.09137)
(0.2375,0.10305)
(0.2500,0.11557)
(0.2625,0.12897)
(0.2750,0.14326)
(0.2875,0.15849)
(0.3000,0.17466)
(0.3125,0.19181)
(0.3250,0.20997)
(0.3375,0.22916)
(0.3500,0.24942)
(0.3625,0.27077)
(0.3750,0.29325)
(0.3875,0.31688)
(0.4000,0.34170)
(0.4125,0.36774)
(0.4250,0.39502)
(0.4375,0.42359)
(0.4500,0.45348)
(0.4625,0.48472)
(0.4750,0.51734)
(0.4875,0.55139)
(0.5000,0.58690)
(0.5125,0.62390)
(0.5250,0.66243)
(0.5375,0.70253)
(0.5500,0.74425)
(0.5625,0.78761)
(0.5750,0.83267)
(0.5875,0.87945)
(0.6000,0.92801)
(0.6125,0.97838)
(0.6250,1.03061)
(0.6375,1.08475)
(0.6500,1.14083)
(0.6625,1.19891)
(0.6750,1.25902)
(0.6875,1.32122)
(0.7000,1.38556)
(0.7125,1.45208)
(0.7250,1.52083)
(0.7375,1.59187)
(0.7500,1.66524)
(0.7625,1.74100)
(0.7750,1.81920)
(0.7875,1.89990)
(0.8000,1.98314)
(0.8125,2.06899)
(0.8250,2.15750)
(0.8375,2.24874)
(0.8500,2.34275)
(0.8625,2.43960)
(0.8750,2.53935)
(0.8875,2.64206)
(0.9000,2.74779)
(0.9125,2.85661)
(0.9250,2.96859)
(0.9375,3.08378)
(0.9500,3.20225)
(0.9625,3.32408)
(0.9750,3.44933)
(0.9875,3.57807)
(1.0000,3.71038)};
\draw[teal!85!black,very thick] (.04,3.55)--(.14,3.55) node[right,black]{uniform position};
\draw[orange!90!black,dashed,very thick] (.04,3)--(.14,3) node[right,black]{uniform cycle label};
\node at (.5,-.73){Local occupied fraction $x$};
\end{tikzpicture}
\caption{Probability densities of $X_0$ from Theorem~\ref{th:local}.
Choosing a cycle label multiplies the spatial density by $d\cdot x$.
The curves cross at $1/d\approx0.71485$.}
\end{figure}

The serial experiment of \cite{FV} describes how a finite sample
joins cycles in the critical window. Here the window grows and we
ask about the rare cycles at the top of the length distribution.
A completed sample does not directly reveal which paths were still
open at an earlier cut. For Luce the same pairing $1/(i+j)$ that
reverses the scan also lets us reconstruct these hidden counts.
Uniform completion then determines the normalization of the extreme
law. The principal eigenfunction determines both the spatial density
inside an extreme cycle and, through its time correlations, the
variance of the span.

The main difficulty is to reduce two quite different states to the same
slow variable, the number of marked paths. Mallows permits direct
averaging over endpoint ranks. Luce retains the original gaps between
labels, so we recover its slow transition probabilities indirectly.
Section~\ref{sec:cubic} treats continuum centering in Mallows under
an additional assumption on the cubic term.

\section{Two ways to expose a permutation}\label{sec:square}
\subsection*{Mallows}
At step $m'$ keep the edges with both coordinates at most $m'$.
Discard closed cycles. The remaining directed paths include isolated
vertices. Keep the pairing of their $m$ heads (missing outputs) and
$m$ tails (missing inputs), each list ordered by label. Independently
in each list choose rank $i=0,\ldots,m-1$ with weight
$p_i=(1-q)q^i$, or no rank with weight $q^m$. The chosen head enters
the new vertex and its edge goes to the chosen tail. With both null
make a fixed point with probability $1-q$, otherwise an isolated
vertex. Append free ends last. Denote this transition by $P$.

To check the weights, count internal inversions, comparisons of
each internal edge with earlier missing rows and smaller missing
columns, and $m^2$ comparisons between the missing lists. The
increments for a birth, fixed point, one choice and two choices
are respectively $2m+1,2m,m+i,i+j$. In the last case the $2m-1$
affected cross comparisons persist, including the comparison of
the two new edges. Each completed edge also costs $1-q$. Thus
return to empty at $n$ has probability $g_n^*=\prod_{i=1}^n(1-q^i)$
by insertion and gives exactly the desired conditional law.

The count has up and down probabilities $q^{2m+1}$ and $(1-q^m)^2$,
and invariant weights $\rho_m=g_\infty^* q^{m^2}/(g_m^*)^2$ by
balance and the renewal limit at zero. The mean excursion length
is $1/g_\infty^*$. Use stationary excursions on the whole line,
biasing the central one by length and choosing its origin uniformly.
Write $\pi$ for the state law. This is the bulk limit at fixed $h$:
a specified finite bracket of complete excursions has weight their
product times $g^*_{\rm left}g^*_{\rm right}/g^*_{\rm total}$.
Summing disjoint nearest brackets loses no mass. In particular
simultaneous reflection preserves the law, and reranking images on
disjoint intervals gives independent Mallows permutations, since
cross inversions depend only on the image sets.

\subsection*{Luce}
After $t$ draws the open paths pair unused labels at offsets $u\le0$
with previously drawn heads at offsets $v>0$, relative to $t$.
On the half-line choose a tail or an unoccupied positive label $j$
with probability $q^j/A$, where
\[
 A=\sum_u q^u+q/(1-q)-\sum_v q^v\ge q/(1-q).
\]
Append $1\to j$, concatenate, erase closures and subtract one from
the offsets. This follows from exponential memorylessness. In finite
volume remove choices beyond $n-t$ and their mass from $A$.
Write $P$ for the ordinary infinite transition and $\pi$ for its
stationary law. Indeed from empty the probability of a head beyond
$k$ is at most $q^k/(1-q)$ by summing the one-step tail bound $q^k$.
A label left unused at age at least $k$ lost to some label beyond
the cut, costing in total at most $q^k/(1-q)^2$ by the pairwise
clock odds. This gives tightness at fixed $h$. Empty communicates
with every matching by sending desired tails directly to heads
and using fixed points elsewhere, or filling the missing labels up
to the greatest head. The empty self-loop gives aperiodicity.
Use the stationary line of length-biased excursions. In the inverse
map, reranking on disjoint label intervals gives independent Luce
rankings and inversion probabilities at distance $k$ are at most
$q^k$. Both facts pass from the half-line by convergence to stationarity
and truncation at surrounding returns to empty.
\subsection*{Flags}
In $K_b(t)$, $b=1,2$, each colour must be present on at least one
path. At the new vertex either do nothing with weight one or give
it one of the colours with weight $z-1$, $z=e^{at}$. Propagate
colours by union. Kill a meeting of different colours or any coloured
closure. Write $K=K_1$ and $J=\partial_z K$. Use $e$ for the row
formed from $\pi$ by forcing a first colour without its weight and
discarding immediate closures. Write $b_0=1-e\one$. The column
$D_0$ is the ordinary chance of closing the unique flagged path
(zero unless there is just one). It is at most $h^2$ for Mallows
and can be of order one for Luce.

Write $I_\ell$ for the mean count of cycles of size $\ell$ per site,
or the expected count per excursion divided by its mean length.
With $A(t,u)=(I-e^{au}K(t))/a$ we obtain
\begin{equation}\label{eq:H}
 \mathcal H(t)=\sum_\ell I_\ell(e^{at\ell}-1)/a
 =\frac{z-1}a\left[b_0+z e A(t,0)^{-1}D_0/a\right].
\end{equation}
Indeed expand over nonempty subsets of one cycle, anchor the first
selection, and sum to its unique closure, which can itself be selected.
This proves the identity for positive $t$ below the first crossing.
Absolute convergence there gives continuation to the left.

\section{The slow mode of a signed Mallows row}\label{sec:fast}
Use row norm $\|\psi\|=\sum|\psi|V_0(m)$ with
$V_0=\exp((hm-4)_+^2)$. For bounded complex $t$, absolute rows after
erasure are dominated by $(1+Ca)P$. For each fixed sufficiently small $h$ the operators
are compact by truncating input counts. At infinity the down weight
ratio tends to zero and the other terms are $O(q^m+q^{2m}V_0(m+1)/V_0(m))$.
Uniformly for small $h$,
\[
 PV_0\le(1+Ca)V_0,\qquad PV_0\le(1-b'h)V_0\quad(hm\ge5).
\]
On the transition strip use Taylor expansion and negative drift.
For $v=hm-4\ge1$ the down ratio is at most $e^{-hv}$, with probability
at least $(1-e^{-4})^2$, and the up excess is at most
$e^{-8-2v}(2hv+h^2)e^{2hv+h^2}$. Successive ratios of $\rho$ decrease
by a factor at most $e^{-2h}$, crossing one at $hm=\log2+O(h)$.
This gives Gaussian tails about the mode on scale $h^{-1/2}$ (the
central $\asymp h^{-1/2}$ weights are comparable), hence bounded
stationary moments of every fixed power of $V_0$ as $h\to0$.

\subsection*{What information survives a cut?}
Use $K_b(0)$ from Section 2, $b=1,2$. There are no new selections.
Take $q=e^{-h}$ and $a=6h^2/\pi^2$.
\begin{lemma}
Fix a vector of flag counts $k$, constants $0<c<C$ and $\epsilon>0$.
For $r_0=\lfloor\epsilon/a\rfloor$,
\[
 \sup_{c\le hm\le C}\ \sup_{\xi,\xi'}
 \|\delta_\xi K_b(0)^{r_0}-\delta_{\xi'}K_b(0)^{r_0}\|_{\rm TV}
 \longrightarrow0 ,
\]
where $\xi,\xi'$ have the same $m,k$ and arbitrary compatible
internal pairings and flag placements. The variation is unweighted.
\end{lemma}
\begin{proof}
Run ordinary choices without consulting the pairings. The record
indicates on each side old, later or null, recording the identity
for a later end and the fixed-point coin when applicable. The numbers
of remaining old ends and all later ends are determined by this
information. In particular it does not say whether two old choices
were on the same path. Killing is tested retrospectively.

An old list remains a prefix because new ends are appended. If
$u$ old ends remain, conditional on an old choice their probabilities
are $(1-q)q^i/(1-q^u)$, $0\le i<u$. The future record probabilities
are unchanged by the identity chosen. Multiplying the successive
conditional probabilities factors the conditional law into two
independent deletion orders. Their exponents are inversion counts
in deletion order. Both lists are exhausted except with probability
at most $2m\exp(-c_1hr_0)$, since a specified remaining old end
has rank below $m$. Restrict to exhaustion.

Remove the initial paths. Regard the old head and tail stubs as
ports. The record fixes all links in the added graph between ports,
and between ports and final ends, before port names are assigned.
There are $r$ links from final tails to ports and $r$ from ports
to final heads by balance. Join them in any order determined by
the record, making $r$ artificial paths. There are now $m$ added
paths with two ports, counting the artificial ones. Components
without ports are already resolved. Each final tail with a port
must pass through initial material and finish at a final head
with a port, by injectivity. Thus $r$ counts the final descendants
of old paths independently of either deletion order.

To see tightness, choose a larger constant $C'>C+2$ with negative
exponential drift for the count near $C'/h$ as in Section 3. The
probability of leaving this range over $r_0$ steps is exponentially
small in $1/h$. Up to exit, with $i$ descendants, the next step
loses one with probability at least $c_2h^2 i^2$. Zeroing at exit
and using Jensen gives $v_{s+1}\le v_s-c_2h^2v_s^2$ for the
expected surviving count. Hence $v_{r_0}\le1/(c_2h^2r_0)$.

Fix a bound on $r$. Name the flagged initial paths and the artificial
added paths. Together they form a bounded set of distinguished vertices
in an alternating permutation of initial and added paths. Following
arrows to the next distinguished vertex gives a permutation of this
set. We show it is asymptotically uniform even given the record.

Choose two distinguished sources. Follow the first to the first
undistinguished initial path, stopping before querying its outgoing
arrow. Follow the second to an undistinguished initial path whose
outgoing rank is within $D=\lfloor m^{2/3}\rfloor$ of the first,
also stopping before querying. Abort on encountering a distinguished
vertex after departure, entering the first prefix during the second
search, or using more than $D+2$ queries per search. Each exposed
history restricts the two bijections only by the arrows already seen.
An unused image of either bijection has conditional probability
between $e^{-2hm}/m$ and $e^{2hm}/(m-2D-4)$: swapping unused images
changes at most $2m$ comparisons. The first search needs at most
two queries. Interior vertices reached during the second search
cannot be revisited by injectivity. The total probability of hitting
a forbidden target is $O(D/m)$. At each query from the added side,
at least $D-O(1)$ nearby targets remain, since an eligible target
already reached would have stopped the search. Missing throughout
therefore costs at most $\exp(-c_3D^2/m)$.

On success swap the two unqueried outputs. The entrances, exposed
arrows and stopping decisions are unchanged. The two disjoint
prefixes have no interior distinguished vertex and can only be
entered at their starts. Thus the continuations are interchanged
and every other successor is unchanged. This is an involution of
successful completions. Its weight ratio lies in $e^{\pm 2hD}$
by the rank difference. The conditional law is consequently
invariant up to $o(1)$ in variation under every source transposition.
Averaging over the finite group gives the uniform law to this error.

Cutting each artificial path restores a specified final tail and
head. Follow the distinguished permutation between successive cuts
to read off the final matching and flag colours. An all-marked
cycle without cuts kills, as does a string with conflicting colours.
Unmarked internal cycles have no effect. Thus the two inputs are
compared by a common random record and the same uniform permutation
on named marks and cuts. All bounds were uniform at fixed $r$ bound.
Remove that bound last by tightness.
\end{proof}

\begin{lemma}\label{lem:row}
Suppose $\|\psi\|=1$, $t\to t_0$ and $\psi(I-K_b(t))/a$ stays bounded.
Along a subsequence the masses at flag counts $k=(k_i)$ converge
to an absolutely summable nonzero row $p$ with no loss of total mass.
If the residual has limiting stratum masses $\alpha$, then $-pG=\alpha$
on finite tests, where
\[
 Gf(k)=t_0\sum_i f(k+e_i)+\sum_i k_i(k_i-1)f(k-e_i)-|k|^2 f(k).
\]
Here $|k|=\sum k_i$ and $e_i$ denotes a unit vector.
\end{lemma}
\begin{proof}
The drift bound gives $O(h)$ weighted variation on $hm\ge5$.
Telescoping for $2J_0^*$ steps, $J_0^*=\lceil h^{-3/2}\rceil$,
costs $O(aJ_0^*)=o(1)$. Thus ordinary evolution from $|\psi|$
dominates the erased variation up to $o(1)$.

From $m\le5/h$ exit above $12/h$ in $O(1/a)$ steps is exponentially
unlikely in $1/h$ by iterating the drift of $e^m$ (factor below
$3/4$ above $5/h$). Monotone count coupling is available since
up at $m$ plus down at $m+1$ is at most one. On this range the mean
gap contracts by a factor at most $1-b'h$ by differencing the drift.
Thus one period $J_0^*$ suffices to couple to stationarity or to a
reference chain from empty ending at $N_0=\lceil h^{-2}\rceil$.
For the latter use its last two periods and the same exit bound.

For a head reset use the probability measure
\[
 Q_H=q^m\delta_{q^m}+\sum_{\text{paths}}p_{\rm tail}\delta_{q^{\rm head}}
\]
with ranks as subscripts or powers, and similarly $Q_T$. After
coupling counts use common choices. If $D$ heads disagree in their
partners, discrepancy never increases and drops with probability
at least $b'h^2D^2$ by choosing two discrepant ends. Hence on intact
histories $\E D\le C/(h^2 J_0^*)$ after the second period by Jensen
and reciprocation. Reset measures differ by at most $2hD$.

Conditioning on return at $2N_0$ gives density
\[ (g^*_{N_0})^2/(g^*_{N_0-m}g^*_{2N_0})=1+o(1) \]
uniformly for $m\le12/h$. Indeed delete the $m$ assigned positions
successively on each side paying geometric rank, then fill the
remaining square. The two deletion sums each give
$g^*_{N_0}/((1-q)^m g^*_{N_0-m})$. The exceptional set costs $o(1)$
by normalization. The returned square has size $2N_0$, spacing
$\delta=h$ and $2N_0h^2\to2$. At its deterministic middle cut we use
the ranks and replacement of \cite[Lemmas A.5 and A.8]{W}. The
pushforward by $l$ of the null atom sits at $1/2$, while $q^m\to1/2$.
For a rank $i$, $q^i$ differs uniformly by $o_{\Pr}(1)$ from $l$ of
its age. Thus both reset measures converge weakly in probability
to the law $\nu$ of
$l(A_*)$, $l(x)=(1+e^{-x})^{-1}$, for the pre-exit age of the
first descent in \cite[Lemma A.7]{W}. The mean excess of its last step is $\pi/\sqrt6$
(where $\pi$ here denotes the circle constant). Finite rank weights
differ by a relative $o(1)$ and one age step changes $l$ by $O(h)$.
Thus these replacements and $hm\to\log2$ hold under $|\psi|$.

For $\epsilon>0$ small put $r_0=\lfloor\epsilon/a\rfloor$.
Replacing $\psi$ by $\psi K_b(0)^{r_0}$ costs $O(\epsilon)$ by
telescoping. Among paths carrying old material the number $r$ drops
with probability at least $b'h^2r^2$ by a double hit. Zero it at exit.
Then $\E r_{r_0}\le C/(h^2r_0)$. This proves tightness of flag counts
by taking $\epsilon$ small first.

\emph{Cancellation.} At fixed flag counts and the same typical
path count the preceding exchange lemma gives agreement of the
surviving rows in total variation up to $o(1)$.
For fixed $k$ the count projection $\beta$ of that stratum satisfies
$\|\beta-\beta P_m\|_{\TV}=O_k(a)$ for the ordinary count kernel:
only adjacent counts feed it and double flag hits cost $O_k(h^2)$.
Telescoping one coupling period gives $\beta=\psi\{k\}\rho+o(1)$
in variation. If all limiting masses vanished, row agreement and
tightness would imply $\|\psi K_b(0)^{r_0}\|_{\TV}\to0$, contradicting
$\|\psi\|_{\TV}\to1$ and the $O(\epsilon)$ cost.

\emph{Averaging.} Name endpoints uniformly within colours.
On fixed strata divide the balance by $h$. Killing and changes
of counts disappear. In coordinates $y=q^{\rm rank}$ the limiting
generators add independently, each equal to
\[
 y(1-y)\partial_y+y(\nu-I).
\]
Indeed an earlier choice has probability $1-y$, a reset has
probability $(1-q)y$, and a double reset costs $O_k(h^2)$.
Simultaneous small shifts give only first derivatives. The support
is $[1/2,1]$, where a common reset of rate $1/2$ ensures mixing.
The smooth flow with bounded resets preserves $C^1$ tests by its
iterated integral expansion, so generator balance implies invariance
also for signed limits. The product invariant law has coordinate
mean $\sqrt c$: from $l(x)$ survival without reset to time $s$ is
$(1-l(x+s))/(1-l(x))$, the conditional excess tail in \cite{W}.
The stationary rate is the reciprocal mean excess by renewal.
Dividing the count balance by $a$ now gives one unit per ordered
pair including self-closures. Only distinct same-colour hits survive.
Optional colours create a fresh path except with probability $O_k(h)$.
This gives the equation and finishes the proof.
\end{proof}

\section{A stopped exchange for Luce}\label{sec:race}
In the next two sections write $w=1/h$, $l=\log w$,
$R_0=\lceil wl^2\rceil$ and $m$ for the greatest head offset
(zero at empty). A bag records the two sets without their matching.
Call a starting probability regular if its bag law is dominated by
a fixed multiple of the stationary bag law plus a measure of mass
$o(1)$. Initial pairings and marks can depend arbitrarily on the bag.

\subsection*{Two bounds on the transfer}
Use row norm given by $V_0=\exp(h(m-R_0)_+/4)$. At fixed $h$ this
is equivalent to the norm given by $V_*=\exp(hm/4)$. For $r=1,2$,
$PV_*^r\le e^{-rh/4}V_*^r+C_h$ by the new-draw tail. Truncate
outputs after $N$ steps to $m\le N$ and all tail ages below $N$,
a finite-rank operation. For initial $m>N$ the whole weight ratio
is $O_h(e^{-hN/4})$. Otherwise the second moment of the final weight
is bounded at fixed $h$. An excessive final maximum costs
$q^N/(1-q)$ in probability. A surviving original tail requires a
new draw beyond the final cut, since all original heads have passed.
Summing the chance of each such label beating each original tail costs
at most $q^{N+1}/(1-q)^2$. Cauchy--Schwarz bounds the lost weight
in this case by $O_h(q^{N/2})$. Erasing marks costs at most
$(1+b|z-1|)^N$. Taking $N$th roots gives essential radius at most
$(1+b|z-1|)e^{-h/4}$, less than one for bounded $t$ and small $h$.
This gives Fredholm index zero by scaling. Uniformly as $h$ decreases,
\[
 PV_0\le(1+o(a))V_0,\qquad PV_0\le(1-c_1h)V_0\quad(m>R_0),
 \qquad \pi V_0^2=O(1).
\]
Indeed the expected excess from a new draw is $O(e^{-hR_0})$ and
the old maximum decreases by one. Use the stationary head tail for
the last bound.

\begin{lemma}\label{lem:race}
Run $N$ ordinary steps with $aN\to s>0$ from regular laws with $k$
fixed named paths. Kill on marked closure. The output laws including
the matching and grouping of names differ by $o(1)$ in total variation
between any two such inputs. This remains true with incompatible
mergers killed. Up to $o(1)$ the grouping is obtained by cutting
a uniform permutation on the names and $r$ auxiliary letters at those
letters, killing any cycle of names alone. The random $r$ is defined
below. For completion to an empty cut, the names have uniform
permutation trace up to $o(1)$.
\end{lemma}
\begin{proof}
\emph{Typical bags.} Throughout $O(w^2)$ steps with probability
$1-o(1)$, $m\le R_0$, tail rates are at most $Cl^2$, and at least
$c_1w/l^2$ tails are slow, of rates in $[1,1+l^{-2}]$.
Indeed at a deterministic half-line cut $t$, measure times in units
giving label $t$ rate one. At time $b'$ the number arrived less $t$,
divided by $w$, has limiting mean ($t\to\infty$ first)
\[
 \int_0^\infty(1-e^{-b'e^{-x}})\dd x-
 \int_0^\infty e^{-b'e^x}\dd x.
\]
It changes sign between two fixed positive times. The unscaled
variance is $O_{b'}(w)$ by independence, so Bernstein bounds the
probability of missing this bracket by $e^{-\Omega(w)}$.
At the lower time sum nonarrival probabilities for rates above $Cl^2$,
giving $O(w e^{-c_2 l^2})$. At the upper time use Chernoff on the
nearest $\lfloor w/(2l^2)\rfloor$ nonpositive offsets. Pass to
stationarity, apply a union bound and use autonomy of the bag.
In particular $c_1w\le A\le Cwl^4$ on these bags.

Stop at the first failure. When a marked head is due the chance
of closing or merging marks is $O_k(l^2/w)$. A given new head has
probability at most $Cl^2/w$, either directly or via its paired
tail. A jump of at least $w/l^4$ or termination thus has probability
at least half. Before interaction the expected number of queries
of marked heads over $2R_0$ rows is $O_k(l^6)$ by counting such
long jumps. A head persists until due unless merged or killed.
The same bound counting all marks allows mergers by charging lost
jumps to at most $k$ mergers. Hence interactions during these rows
cost $o(1)$. Also at any prescribed row after $2R_0$ steps a marked
head is due with probability $o(1)$, since a query in the last
$2R_0$ steps had to send it there. Contact through a chosen tail
or immediate self-closure of a new mark costs $O_k(l^2/w)$.

Use the first $2R_0$ steps to couple bags. For $m\le R_0$ exactly
$R_0$ available labels are at offsets $\le R_0$. Share exponential
clocks beyond $R_0$. Unless a label beyond $2R_0$ beats one of
those $R_0$ labels, all have been used and the remaining sets
agree. Failure costs at most $R_0 q^{R_0}/(1-q)$ per chain. This
works even for arbitrary old tails. Use fresh common residual clocks
after successful coupling.

\emph{The future record.} From this new cut expose the clocks of
available positive labels and the sorted times $y$ of the $M$
old tails, hiding their assignment. Its conditional weights are
$\prod_i\exp(-r_i y_{\sigma(i)})$ for rates $r_i=q^{u_i}$.
The rows choosing these tails are called slots. All tails have
been used by the end with probability $1-o(1)$ by the same
overtaking bound. Remove the old paths and leave slot outputs blank.
Each old head and each fresh final tail leads either to a slot
or to a final head. The number $r$ of old heads leading to final
heads equals the number of fresh tails leading to slots. Exactly
these latter strings give final paths containing old material,
independently of assignment. Join the $r$ loose heads to the $r$
loose slots in record order, inserting an auxiliary letter on
each join.

With high probability $r\le l^{12}$. In ordinary evolution the
number $i$ of paths carrying old material never increases. Over
$R_0$ steps either it halves or at least $i/2$ original heads with
old material are queried, since each is due. Before halving each
query decrements with probability at least $i/(Cwl^4)$ by hitting
an old-material tail. Zero the count at bad-bag stopping.
If halving or stopping has probability at least half, use its loss.
Otherwise sum the predictable trials through the halving trial.
Either way the expected loss is at least $c_1 i^2/(wl^4)$.
For stopped means $i_b$ this gives $1/i_{b+1}\ge1/i_b+c_1/(wl^4)$
while positive by Jensen. Iterating over order $w/l^2$ blocks gives stopped
mean $O_s(l^6)$.

\emph{Separating the letters.} A marked old path must not immediately
precede an auxiliary letter. At the new cut the marked heads are
within $wl/4$ with high probability. Indeed throughout the preliminary
steps there are at most $w^{7/8}$ heads beyond that distance with
high probability by the upper deterministic time estimate (mean
$O(w^{3/4})$) and Chernoff. Each marked jump there costs at most
$Cl^2w^{-1/8}+O(w^{-1/4})$ through matched tails or directly.
Apply the query bound since all initial heads came due.
Every head $i\le wl/4$ has at least $w^{1/5}$ other heads among
the next $\lfloor\sqrt w\rfloor$ rows with high probability by
the lower deterministic time (mean at least $c_1 w^{1/4}$).

Before conditioning on the record exchange the future outputs at
$i$ and one such neighbor. Both lack incoming arrows after removing
old paths. This exchanges their loose status and preserves $r$.
Numerators cancel in the ranking likelihood. The intervening
$\le\sqrt w$ denominators differ by $O(l^2)$ in current units on
good histories, since each chosen rate is bounded at its draw
and intervening rescaling is at most $e^{1/\sqrt w}$. Both
denominators exceed $c_1w$, giving ratio $1+o(1)$. Summing images
over neighbors with at most $l^{12}$ loose choices in each image
bounds the probability of $i$ loose on good histories with
$r\le l^{12}$ by $(1+o(1))l^{12}/w^{1/5}$. Thus discard bad
records once, before the next argument. For terminal completion
stop at the first empty cut after another $2R_0$ steps. This is
finite almost surely and determined without assigning old times
since emptiness only needs the number of old tails used and the
other draws. Then $r=0$.

\emph{Stopped exchange.} The fixed routing now assigns to each old
tail a distinct outgoing slot through its old head. The $k+r$
distinguished letters sit on separate tails just before their slots.
Let $\F_0$ contain the state at the new cut, the exposed future
record and any independent randomization for choosing two sources.
Retain only record tests measurable there, including the bound on
$r$ and separation of the letters. Estimates using the actual
intervening bags above bound the probability of failing these tests.
We do not condition the assignment on those intervening bags.
After $j$ queries let $\F_j$ also contain the slots queried and
their images. Each next slot is $\F_j$-measurable, so by cancelling
the revealed factors the remaining bijection keeps the product
rule on the unused rows and columns.

Let $G$ require all $M$ old-tail times $y_i\le l^2$ and
at least $w/l^5$ slow occupants at times $\le l^{-2}$. Its failure
on typical starting bags is smaller than any inverse power of $l$
by independence and Chernoff. For each exploration, keeping the
filtration constant after stopping, the nonnegative martingale
$Z_j=\Pr(G^c\mid\F_j)$ therefore satisfies
\[
 \Pr\{\max_j Z_j>1/2\mid \text{starting state}\}
 \le 2\Pr(G^c\mid\text{starting state})
\]
on typical starting bags at the new cut. This bound averages over
records. It need not hold with the same right side for every record.

During at most $4\sqrt w$ exposures, any specified unused occupant
jointly with $G$ has conditional probability $\le Cl^5/w$ at the
next slot. Exchange it with any of at least $w/(2l^5)$ unused slow
occupants at small times. The log weight change
$(r_i-r_j)(y-y')$ is bounded below by a negative constant,
and the image identifies the source by locating $i$.
Conversely while the posterior is at least half every unused slow
$i$ has probability $\ge c_1/(wl^9)$. From assignments in $G$
swap $i$ first with a slow occupant at small time, then into the
query. Exclude the two involved positions as auxiliaries.
The first loss is bounded by $l^{-2}l^2$, the second by the small
starting time and the rate bounds. There are at least
$\lfloor w/(3l^5)\rfloor$ choices and at most $M^2$ preimages
per target, with $M\le R_0$.

Use $\lceil l^{32}\rceil$ bins of width $l^{-30}$, including the right endpoint. Some bin contains outgoing slots
following at least $c_1w/l^{34}$ slow tails, known from routing
alone. From each of two distinguished sources in turn follow arrows
to an undistinguished tail with outgoing slot in this bin. Stop
before querying it. Abort on a distinguished hit, hitting the
previous prefix, or exceeding $\lfloor\sqrt w\rfloor$ queries per
search. By injectivity all reached interior tails including the
first stopped tail are unavailable. Thus hits on $G$ cost
$O((k+l^{12})l^5/\sqrt w)$. Each continuing trial before posterior
failure succeeds with probability at least $c_1/l^{43}$ even after
deletions. Truncation costs at most $2e^{-c_1\sqrt w/l^{43}}$.
The posterior threshold is used only in the bound.
Success is determined by the exposed prefixes and the record,
without testing $G$ or its posterior. On a successful transcript
both terminal slots remain unqueried. Exchanging their images
fixes the first query and answer, then inductively every next query,
answer and stopping decision, including the second search.

Exchange the two unqueried images on success. This involution
preserves the searches, swaps just the two successors in the
distinguished trace and changes log weight by $O(l^{-28})$.
Thus for each record-chosen transposition the mean conditional
variation error on retained records is $o(l^{-12})$. Factor a
conditionally uniform permutation into at most $k+r$ such swaps
and telescope by invariance of variation under relabeling.
Each comparison uses the original conditional law against one
transposition, with the preceding relabeling applied to both.
Thus no estimate under a law conditioned on earlier successes is
needed. The accumulated error is $(k+l^{12})o(l^{-12})=o(1)$.
The trace is uniform up to $o(1)$ in mean conditional variation.
After coupling bags the subsequent record, auxiliary joins and
wholly new paths are common. Cutting the same trace at the joins
therefore gives identical outputs or identical killing, regardless
of undistinguished internal cycles. At terminal completion all $k$
names share one cycle with probability $1/k+o(1)$.
\end{proof}

\section{Recovering open paths from completed samples}\label{sec:probe}
Still in Luce, put $Q(k,k)=-k^2$ and $Q(k,k-1)=k(k-1)$ for
$k\ge2$ in the second formula, with other entries zero.
For independent uniform probes in fixed bounded intervals in
$a$-units on the stationary line, the limiting probability of
one common cycle is computed by inserting marks, evolving with
$Q$ between insertions and paying $1/k$ at terminal count $k$.
Indeed restrict to a finite box with margins $B$. By the finite
radius input and the outside inversion estimate in
Section~\ref{sec:finite}, the cost per tag is $O(e^{-b'B})$.
In a box of $n'$ labels the limiting value of $an'$ is $2\tau$
in the notation of \cite{FV}. Indeed $an'=(12/\pi^2)n'h^2$.
At fixed box and positive probe widths, independent continuous
fractions are distinct and interior almost surely. Integrate
\cite[Theorem 1.2]{FV} by bounded convergence. Rounding costs
$o(1)$ in variation relative to discrete uniform sampling. Send $B$
to infinity afterwards. No uniform Luce limit for coalescing marks
is needed. A freeze
before the last insertion precludes success. Although the Luce
scan there is decreasing, $H(i,j)=1/(i+j)$ satisfies $QH=HQ^\top$
and insertion on either side has the same effect. Exponentiate on
finite downward sets and move gaps and insertions across the pairing
starting with $1/(i+1)$ for the last mark. The order may thus be
reversed. For two clusters of sizes $k,l'$ shrinking to points
distance $s$ apart the answer tends to
$\sum_j(e^{sQ})_{kj}/(j+l')$ by finite matrix continuity.

\begin{lemma}
From any regular start with $k$ marked paths the probabilities
$P_h(k,j;N)$ of $j$ survivors without closure tend to
$(e^{sQ})_{kj}$ when $aN\to s>0$. For multiple colours kill
incompatible mergers and use diagonal $-|k|^2$ and downward
rates $k_i(k_i-1)$. Surviving counts at positive time are tight
even for unbounded starting counts.
\end{lemma}
\begin{proof}
First choose one probe in $[-\epsilon,0]$ and another in
$[2\epsilon,3\epsilon]$. Their common-cycle probability has
liminf at least $e^{-4\epsilon}/2$. The first must survive to the
second. Direct contacts and immediate closures cost $o(1)$ by
the prescribed-row bound, and terminal agreement on two open
paths has probability $1/2+o(1)$ by Lemma~\ref{lem:race}.
Hence survival to $\lfloor\epsilon/a\rfloor$ has liminf at least
$e^{-4\epsilon}$ for any regular one-mark start by row agreement.
Here and below condition on retained events only on subsequences
of positive limiting mass, since other events cost their mass.
The autonomous bag retains domination at every deterministic time.

With the same auxiliary count $r$ in the exchange, one name survives
with probability $r/(r+1)$ and $k$ stay separate with probability
\[
 \frac{r(r-1)\cdots(r-k+1)}{(r+1)\cdots(r+k)}
\]
(zero for $r<k$), since they must occupy distinct gaps. The deficit
is at most $k^2/(r+1)$ by summing $(2i-1)/(r+i)$ for
$i=1,\ldots,k$ when $r\ge k$, and trivially otherwise.
Run the same ordinary history with just one of the $k$ names
distinguished. Neither the preliminary evolution nor the number
of loose links depends on which names we track. Extend $r$ arbitrarily
on the exceptional records, whose probability tends to zero.
At $N=\lfloor\epsilon/a\rfloor$ the one-name estimate gives
\[
 \limsup_{h\downarrow0}\E\frac1{r+1}
 \le 1-e^{-4\epsilon}.
\]
Consequently the limsup of the probability of any interaction among
the $k$ names is at most $k^2(1-e^{-4\epsilon})$. By monotonicity
any interaction in scaled time at
most $\epsilon$ costs $O_k(\epsilon)+o(1)$, including the preliminary
steps. Applying this to earlier survivors split by count gives
the same error for shifting a positive observation time by $\epsilon$.

Now insert $k$ independent probes in $[-\epsilon,0]$ and $l'$ in
$[s,s+\epsilon]$. At fixed $\epsilon$ consecutive grid positions
are separated by more than $2R_0$ except with probability $o(1)$.
Condition on positions. Contacts at insertion are negligible,
and interactions within clusters cost $O_{k,l'}(\epsilon)+o(1)$.
Apply row agreement across the middle gap and complete after the
right cluster. Sending $\epsilon$ to zero last gives
\[
 \sum_j\frac{P_h(k,j;N)-(e^{sQ})_{kj}}{j+l'}\longrightarrow0 .
\]
The probes $l'=1,\ldots,k$ suffice since the matrix is the Gram
matrix of $x,\dots,x^k$ in $\dd x/x$.

At fixed $j$ the grouping weights in the uniform trace are
proportional to the product of group factorials, by ordering names
within distinct gaps. The ordered-pair chain gives the same weights.
A group of size $m$ has $m!(m-1)!$ merge histories, and interleaving
cancels the $(m-1)!$ factors. Holding and killing depend only on
total count. Excluding mixed groups therefore gives the stated
coloured chain. Finally mark any fixed $K$ paths, discarding a
negligible shortage. Their separate survival tends to $e^{-K^2s}$,
whereas the gap ratio tends to one as $r\to\infty$. Taking $K$
large last proves tightness of $r$, which bounds all descendants
even if we restart tracking all material after the preliminary steps.
\end{proof}

Call bounded rows admissible if their absolute bag marginals have
the same domination as regular laws and their variations have tight
flag counts. In particular $e$ is admissible with limiting mass one
at count one.
\begin{lemma}\label{lem:lurow}
The conclusions of Lemma~\ref{lem:row} hold for Luce with the limit equation required
only for admissible residuals. Bounded rows with bounded residual
are themselves admissible. For admissible residuals the equation
also holds for rows of vanishing norm with $p=0$.
\end{lemma}
\begin{proof}
Write $\alpha_h=\psi(I-K_b(t))/a$. For unit rows the drift gives
$O(h)$ weighted variation above $R_0$. Replacing by
$\psi K_b(0)^{2R_0}$ costs $o(1)$ by telescoping. Coupling the
erased bags to stationarity thus gives regular domination, and
the unweighted variation tends to one. Replacement for
$\lfloor\epsilon/a\rfloor$ steps costs $O(\epsilon)$, so positive-time
tightness gives tight counts. If all stratum masses vanished in
the limit, apply Lemma~\ref{lem:race} to the real and imaginary
positive and negative parts on each fixed stratum. Nonnegligible
parts normalize to regular laws, so their evolved rows cancel in
variation, contradicting the replacement for small $\epsilon$.

For forced insertion $J_i$ the row $\psi J_i$ is admissible with
limiting counts shifted up by one. Indeed use the $2R_0$ replacement,
trim initial counts and apply the prescribed-row and contact bounds.
Write
\[
 \beta_h=\psi(I-K_b(0))/a=\alpha_h+\frac{z-1}a\sum_i\psi J_i,\qquad
 \psi-\psi K_b(0)^N=a\sum_{r=0}^{N-1}\beta_h K_b(0)^r .
\]
On finite tests bounded convergence of the step functions gives
$p-p e^{sQ}=\int_0^s\beta e^{vQ}\dd v$ with the coloured generator
and limiting masses $\beta$. Differentiate at zero since $Q$
takes finite tests to bounded finite tests and each initial count
runs a finite chain. This gives $-pG=\alpha$ as required, including
$\alpha=0$ for vanishing row norm.
\end{proof}

\section{Locating the pole and computing its residue}\label{sec:pole}
For one colour encode $p$ by $P_*(x)=\sum_{k\ge1}p_k x^k$.
A limiting null equation becomes
\[
 ((1-x)P_*')'+t_0P_*=0,\qquad P_*(0)=0.
\]
The flux vanishes at one since a nonzero limiting flux forces logarithmic
divergence. Hence $P_*'$ is bounded there. Integration against the
conjugate forces $t_0$ real positive. The bounded solution normalized
at one is $\sum_{r\ge0}(-t_0(1-x))^r/(r!)^2$ by substitution and
uniqueness (integrate twice from one on a short interval).
The only possibility with $\Re t_0\le\lambda$ is $\lambda$ itself.

For two colours and real $0\le t_0<\lambda$ there is no nonzero
positive limiting null row. Test with $f_i f_j$ for
$f_k=\int_0^1 x^{k-1}F(x)\dd x$. Integration by parts gives
$\lambda f_{k+1}=k^2 f_k-k(k-1)f_{k-1}$ with the last term omitted
at one. Both single-colour terms are negative and the remaining term
is $-2ij f_i f_j$. A linear cutoff from total count $M$ to $2M$
justifies testing: the commutator is uniformly bounded since
$f_i\le1/i$ and $(i+j)^2/(ij)\le2(i+j)$.

At $t=0$ the radii are below one. Otherwise quasi-compact positivity
gives a positive eigenrow at radius at least one, impossible since
every state can lose mass in finitely many steps. The essential
bounds hold throughout fixed bounded parameter sets for small $h$.
A real crossing of one must therefore occur through a positive
eigenrow by continuity of the isolated spectrum and upper
semicontinuity of the radius. For one colour and $t>0$ we also
have irreducibility. In Mallows merge flagged paths, close ordinary
paths, create paths and move individual ends to the back to reorder
either list. In Luce visit heads in order, sending each to the next
path's tail and the last to the following label, with fixed points
in gaps. The sole flagged head is now at offset one. Send it to a
designated flagged target head at a distant cut. At that target's
tail row choose the old missing label. Place all target tails
strictly after the first step and send the others directly to
their heads, flagging as needed. Hence a positive radius above the
essential bound is simple and strictly increasing there by pairing
positive eigenvectors. Thus up to any fixed $0<s<\lambda$,
a crossing for arbitrarily small $h$ contradicts the corresponding signed-row lemma.
Both inverses $(I-K_b(s))^{-1}$ have norm $O(1/a)$: otherwise apply
the positive inverse to positive unit rows and normalize for an
approximate null sequence of residual $o(a)$. For one colour the same
bound holds on compact complex sets avoiding Bessel eigenvalues by
the signed argument and the Fredholm alternative.

\subsection*{The normalization equation}
Border $A=A(t,0)$ by the map
\[
 (\psi,b)\longmapsto(\psi A+b e,\ \psi\one).
\]
Its inverse stays uniformly bounded near $\lambda$. Otherwise
take unit approximate null pairs approaching that point, using
Fredholm index zero. The entrance tends in counts to one flag of
mass one (the immediate closure probability is $o(1)$). Thus for a
nonvanishing row norm the lemma gives
$((1-x)P_*')'+\lambda P_*=b$, with both endpoint values zero.
Testing against $F$ gives $b=0$, then $P_*=0$, impossible.
For vanishing row norm test the first stratum directly in Mallows,
where $A$ on its indicator is bounded. In Luce use the vanishing
case of Lemma~\ref{lem:lurow}.
Denote the analytic inverse on $(0,1)$ by $(\psi_h,b_h)$. In any
subsequential analytic limit, integration against $F$ gives
$b(t)\int F=(t-\lambda)\int F P_*(\cdot,t)$. At $\lambda$ the
normalized solution is $F$. Cauchy estimates on the bounded rows
therefore give $b'(\lambda)=N/\int F>0$. Here and below convergence
of coefficient subsequences follows by normal families and tightness,
with zero row limits handled as above. Thus there
is exactly one simple zero $t_h\to\lambda$ in a smaller disk, by
Rouch\'e's theorem. It is real by conjugation and the first radius
crossing by the preceding exclusion and continuity. The row there
is the probability Perron row $\nu_h$. Solving the bordered system
gives a simple inverse pole with uniformly bounded regular part by
Cauchy's formula on the disk boundary. In particular
$eA^{-1}=-\psi_h/b_h$.

For Mallows the coefficient in \eqref{eq:H} of $(t_h-t)^{-1}$ therefore tends to
\[
 \lambda F'(0)\int F/N=\lambda .
\]
Indeed $\nu_hD_0/a\to F'(0)$ by the one-flag endpoint calculation,
$F'(0)=jJ_1(j)/2$, $\int F=2J_1(j)/j$ and $N=J_1(j)^2$ by the Bessel
equation. This cancellation fixes the additive constant in the Gumbel law.

For Luce remove the large closing hazard by writing
$U_*=(I-K(0))^{-1}D_0$. This is a success probability, at most one,
and
\[
 (I-K(t))^{-1}D_0=U_*+\frac{z-1}a A(t,0)^{-1}J U_* .
\]
Thus \eqref{eq:H} has locally bounded regular parts near $\lambda$
and is locally bounded off the Bessel eigenvalues by the inverse
bounds. Analytic Fredholm continuation on each fixed bounded disk
for small $h$ agrees with the series on its convergent half-plane
by uniqueness.

\emph{Direct normalization by completion.}
The column $U_*$ counts the event that all present flags ultimately
close together. Indeed $K(0)$ propagates until the first flagged
closure, and $D_0$ counts precisely success at that step.
By Lemma~\ref{lem:race}, for every regular law on $j$ flagged paths
its average tends to $1/j$. We only apply this averaged assertion.

Write $F(x)=\sum_{k\ge1}p_k x^k$. The normalized rows $\nu_h$
have these limiting count masses by the bordered equation.
By the forced-insertion argument in Lemma~\ref{lem:lurow},
$\nu_h J$ is a positive admissible subprobability with limiting mass
$p_k$ at $k+1$ and zero at one. On each fixed stratum of positive
limiting mass its normalization is regular. The other fixed
strata contribute vanishingly, and tightness controls the tail
since $0\le U_*\le1$. Hence
\[
 \nu_h J U_*\longrightarrow
 \sum_{k\ge1}\frac{p_k}{k+1}=\int_0^1 F(x)\,\dd x .
\]
In \eqref{eq:H} the only singular term is
$-z((z-1)/a)^2\psi_h(t)JU_*/b_h(t)$. Thus the coefficient in
the convention $(t_h-t)^{-1}$ is exactly
\[
 B_h=R\left(\frac{R-1}{a}\right)^2
 \frac{\nu_h J U_*}{b_h'(t_h)}
 \longrightarrow \lambda^2\frac{(\int_0^1 F)^2}{N}=\lambda .
\]
Here $b_h'(t_h)\to N/\int_0^1 F$ by the analytic subsequence
argument above, and the last equality uses the same Bessel
identities as in Mallows. This computes the extreme normalization
without a separate limit theorem for the length at a tagged site.

On each bounded vertical segment through $\lambda$ the
pole-subtracted transform and its first derivative stay bounded in
a neighborhood, by the inverse estimates away from the disk.

\subsection*{Elapsed time}
Replacing $A$ by $A(t,u)$ costs $O(|u|)$ in norm. The same border
therefore gives a single analytic zero $T_h(u)$ on fixed small disks,
with uniformly bounded derivatives on smaller disks. For real $u$
it is the Perron crossing by local simplicity and continuation, hence
$g_h(T_h(u))=-u$. Write $\Pi_h$ for the Perron projection at $t_h$.
The coefficient of $(t_h-t)^{-1}$ in $A(t,0)^{-1}$ is $d_h\Pi_h$
by differentiating the simple eigenvalue.

For Luce the effective extra source in the untilted equation is
$(e^{au}-1)\psi K(t)/a=u\psi+o(1)$ for bounded rows with bounded
tilted residual. First obtain admissibility of $\psi$ by its $2R_0$-step replacement
and bag coupling from $m\le R_0$, which require only a bounded
residual. Then ordinary one-step domination with at most one new
mark gives admissibility of the extra source.
On the moving zero the normalized row satisfies the lemma with
an additional scalar term. Subsequential analytic limits obey
\[
 ((1-x)P_*')'+(T(u)+u/x)P_*=0,\quad P_*(0,u)=0,\quad P_*(1,u)=1 .
\]
Cauchy bounds give summable coefficients also for the derivatives,
and integration gives vanishing flux at one for each. Differentiating
once and twice and testing against $F$ yields $T'(0)=-d$,
$W=\partial_u P_*(\cdot,0)$ and $-T''(0)=V$. In fact
$VN/2=\int_0^1(1-x)F^2((W/F)')^2\dd x$ by parts. The ratio is
regular at zero and cannot be constant by the equation for $W$.
Consequently $d_h\to d$ and, uniformly,
\begin{equation}\label{eq:move}
 T_h(u)=t_h-d_h u-\tfrac12 V_hu^2+O(|u|^3),\qquad V_h\to V .
\end{equation}
The moving inverse coefficient is $d_h\Pi_h+O(|u|)$ in norm by
contour integration. In particular the projections stay bounded.

\section{Counting rare cycles}
\subsection*{Why bounded frequencies suffice}
\begin{lemma}
Let $\mu_h$ be positive measures on $[0,\infty)$ with finite
Laplace integrals for positive damping. Suppose on every fixed
$|\xi|\le K$, for small enough $h$ and $0<\delta<\delta_K$,
\[
 \int e^{(-\delta+i\xi)y}\,\mu_h(\dd y)
 =\frac{B_h}{\delta-i\xi}+E_{h,\delta}(\xi),\qquad B_h\to B,
\]
where the remainders have uniformly bounded $C^1$ norm on that
interval. Then for every $Y_h\to\infty$, $\mu_h(Y_h+\dd v)$
converges vaguely to $B\,\dd v$. If $t_h\to t>0$ then
\[
 \int_{[Y_h,\infty)} e^{-t_h(y-Y_h)}\,\mu_h(\dd y)\to B/t .
\]
\end{lemma}
\begin{proof}
Subtract the damped comparison measure $B_h e^{-\delta y}\dd y$
on the half-line. For a Schwartz function $\phi$ with smooth
compact Fourier support the error in integrating $\phi(y-Y)$
is bounded by $C_\phi/(1+|Y|)$: Fourier inversion gives the
integral of $\widehat\phi(\xi)E_{h,\delta}(\xi)e^{-iY\xi}/(2\pi)$
with the convention $\phi(x)=\int e^{ix\xi}\widehat\phi(\xi)
\dd\xi/(2\pi)$. Integrate by parts once for $|Y|\ge1$.

Choose one such nonnegative function at least one on $[0,1]$
by squaring the modulus of a dilated test nonzero at zero and
rescaling. The comparison integral is uniformly bounded. Fatou
therefore gives a bound on every unit bin of the undamped measures
with one common constant for all sufficiently small $h$. This
justifies removing the damping for each band-limited test by
domination. The half-line comparison then tends after translation
to full Lebesgue measure times $B$.

For a compactly supported continuous test convolve with
$A\eta(A\,\cdot)$, where $\eta$ is a Schwartz function of integral
one with smooth compact Fourier support. The approximation converges
uniformly on bounded intervals and in the sum of unit-bin suprema
by rapid decay outside the support enlarged by one. Thus take
$h\to0$ first at each fixed $A$, then $A\to\infty$. Finally the
limiting measure gives no mass to the origin. Truncate the desired
exponential test at a fixed positive endpoint and control the
remaining tail by the unit-bin bound with $t_h\ge t/2$.
\end{proof}
For any $Y\to\infty$ we claim
\begin{equation}\label{eq:tail}
 \sum_{a\ell\ge Y} I_\ell\sim a e^{-t_hY}.
\end{equation}
Give $y=a\ell$ mass $I_\ell e^{t_hy}(1-e^{-y})/a$. Translate by $-Y$.
This measure converges vaguely to $\lambda\,\dd y$. Indeed damp by
$e^{-\delta y}$ before translation. Its positive-sign Fourier transform
before translation is the difference of $\mathcal H$ at $t_h-\delta+i\xi$
and one unit to the left. Subtract $B_h/(\delta-i\xi)$ for the exact
pole coefficient $B_h\to\lambda$. Apply the preceding lemma using
the uniform regular part and derivative bounds.
Undo the tilt on the positive translated half-line, using the bin bound
for its tail. The integral is $\lambda\int_0^\infty e^{-\lambda v}\dd v=1$,
proving \eqref{eq:tail}. No uniform estimate at diverging frequencies
was needed. The same argument allows strict inequality and shows that
$y-Y$ is tight under normalized tail intensity.

\begin{lemma}[Unmarked gaps]\label{lem:gaps}
For the ordinary transition $P$ and the weight $V_0$ of either model,
there is a constant $C$ independent of small $h$ such that
\[
 \sup_{r\ge0} P^r V_0\le C V_0.
\]
\end{lemma}
\begin{proof}
Outside $hm<5$ in Mallows, or outside $m\le R_0$ in Luce,
Sections~\ref{sec:fast} and~\ref{sec:race} give
$PV_0\le(1-\beta h)V_0$ for some $\beta>0$. On the remaining
states $1\le V_0\le e$ and $PV_0\le(1+C_0a)V_0$.
Since $a=ch^2$, these bounds give on the whole space
\[
 PV_0\le(1-\beta h)V_0+C_1 h .
\]
As $P\one=\one$, iteration gives
$P^r V_0\le(1-\beta h)^r V_0+C_1/\beta$. Use $V_0\ge1$.
\end{proof}

For an interval of scaled length $T$ let $N_k$ count wholly contained
cycles of length at least $k$. With $s=3\lambda/4$,
\begin{equation}\label{eq:two}
 \E N_k(N_k-1)\le C(T+T^2)/(e^{ask}-1)^2 .
\end{equation}
Indeed charge a nonempty subset on each of two different cycles
at cost $e^{as}-1$ per selection. Order their first and last selections,
allowing a singleton of either colour. At these events force the colour,
forgetting all its flags at the last selection. This relaxes subsequent
constraints and costs $O(a)$ per event by the one-step drift bounds.
Count a singleton once. A connected group of selection spans with
$r$ distinct event sites has $r-1$ intervening active gaps. Positivity
allows us to sum each gap over all lengths, using the one- or
two-colour inverse bound of Section~\ref{sec:pole} at $s<\lambda$.
The resulting norm is $O(a^r(1/a)^{r-1})=O(a)$ per group.

There are one or two groups. Allow $O(T/a)$ choices for the first
site and, for two groups, $O(T/a)$ choices for the intervening
unmarked length. By Lemma~\ref{lem:gaps} every such power is
bounded in weighted row norm. The initial row $\pi$ has bounded
norm and the final test is one. The total charge is therefore
$O(T+T^2)$. Each selected subset identifies its cycle in the
permutation, and a cycle of length at least $k$ has total nonempty
subset weight at least $e^{ask}-1$. This gives~\eqref{eq:two}.

\section{Measuring the profile by random cuts}\label{sec:bridge}
Work under stationary tail intensity normalized to a probability.
Sample each cycle site independently with probability $p=1-e^{-at_h}$.
With probability tending to one there are at least two samples.
Use the $r$ sites strictly between the first and last samples.
Split them into $b$ consecutive pieces of sizes $r_i\ge0$. Put
$y_i=a$ times the occupied count in piece $i$. Write
$z_0=z(1-p)$, $t_0=t-t_h$ and
\[
 E=e+\frac{z_0-1}a e A(t_0,0)^{-1}J,\qquad
 D=D_0+J A(t_0,0)^{-1} z_0 D_0/a .
\]
The kept intensity divided by $a$, summed over splits with weight
$(a/Y)^{b-1}$ and tilted by $\exp(ty+\sum_i(v_i y_i+u_i ar_i))$, is
\begin{equation}\label{eq:split}
 (pz/a)^2 Y^{1-b} E\left[\prod_i A(t+v_i,u_i)^{-1}\right]D .
\end{equation}
Each forced endpoint costs $pz$. Outside them unselected sites of
the cycle have weight $z_0$. Before the first endpoint either start
there or propagate an earlier selection to it. At the last endpoint
either close or propagate to the unique closure. These alternatives
give $E,D$. Each interior sum includes zero steps, so repeated cuts
carry no extra vertex. The expansion is absolutely convergent near
the real pole from below when the middle factors have strict slack:
$|z_0-1|$ is dominated by a fixed subcritical selection weight.
This domination is used only for small imaginary parts.
For Luce use $A(t_0,0)^{-1}D_0/a=U_*+(z_0-1)A(t_0,0)^{-1}JU_*/a$
to bound the exit uniformly on fixed frequency segments.
For larger bounded imaginary parts the right side continues
meromorphically by Fredholm, since the elapsed tilt preserves
the essential gap. The positive completed sum converges on a real
neighborhood of each line with strict slack.
Positivity on completed histories then gives analytic continuation
on the vertical lines used below. For $b=1$ without extra tilts
the transform is
$\mathcal H(t)-\mathcal H(t_0)-p\mathcal H'(t_0)/(a(1-p))$.
Thus $(pz/a)^2 E d_h\Pi_h D\to\lambda$ at $t=t_h$.

\subsection*{Interior fluctuations}
Set $X_i=ar_i/Y$, $Z_i=(ar_i-d_h y_i)/\sqrt Y$ and take
$v_i=-d_h\theta_i/\sqrt Y$, $u_i=\theta_i/\sqrt Y+\beta_i/Y$
for fixed real parameters. By \eqref{eq:move} the poles in $t$ are
$t_h-(q_i+o(1))/Y$, $q_i=d\beta_i+V\theta_i^2/2$.
For $b=1$ tilt at the moving pole and translate as in \eqref{eq:tail}.
The residue tends to $\lambda$ and all bounded-frequency remainders
are uniform. Undoing the tilt gives limiting moment generating
function $e^{q_1}$, in particular $ar/Y\to d$ in probability.

For $b\ge2$ take $M>1+\max |q_i|$ and $t=t_h-M/Y+i\eta/Y$.
Divide \eqref{eq:split} by $Y$. The limit at fixed $\eta$ is
$\lambda d^{b-1}\prod_i(M-q_i-i\eta)^{-1}$ since the projections
multiply to themselves. On $|\eta|\le KY$ the bound is
$C_K(1+|\eta|)^{-b}$ by the same pole estimates. Fourier inversion
against translated band-limited tests now gives a constant density:
its value is the inverse transform of this product at one, namely
the convolution of the one-sided exponentials there. Unit-bin bounds
and removal of the tilt work as before. The factor $e^{-M}$ cancels,
and under normalized kept tail intensity,
\[
 \E\sum_{\rm splits}(a/Y)^{b-1}e^{\sum_i(\theta_i Z_i+\beta_i X_i)}
 \longrightarrow d^{b-1}\int_{\sum x_i=1,\ x_i\ge0}
 e^{\sum_i q_i x_i}\,\dd x_1\cdots\dd x_{b-1}.
\]
After normalization these are uniform simplex spacings with
$X_i=dx_i$ and independent conditional normal increments of
variances $Vx_i$.

Let $Z_Y(s)$ accumulate the discrepancy $Z_i$ through fraction $s$
of the interior, linearly interpolated. To exclude short spikes,
take three pieces and $1/Y\le\delta\le1$. Tilt the middle alone by
$\theta Z_2/\sqrt\delta-\kappa X_2/\delta$.
For small fixed $\kappa>0$ then small fixed $|\theta|>0$ of either
sign, \eqref{eq:move} gives pole slack at least $c_0/(\delta Y)$
relative to $t_h$. On a small frequency interval at real part
$t_h-1/Y$ the middle inverse costs $C\delta Y$, the other two
$CY/(1+Y|\Im t|)$. Thus the integrated absolute bound in
\eqref{eq:split} is $C\delta$. A positive unit-bin majorant supported
in frequency there and summation after untilting give the same
bound for the expected weighted split sum of this exponential.
For even $p_0\ge4$ it follows that
\[
 \E\sum_{\rm splits}(a/Y)^2\one_{X_2\le C_1\delta}|Z_2|^{p_0}
 \le C\delta^{1+p_0/2}.
\]
On $d/2\le ar/Y\le2d$ rounding two cuts down costs $O(a/\sqrt Y)$
per value and cell areas are $O((a/Y)^2)$. The same bound follows
for the expected double integral of the increment power over
$|s-t|\le\delta$ on this event, also for $\delta<1/Y$ by the
$O(\sqrt Y)$ Lipschitz bound. Dyadic summation bounds the expected
fractional Sobolev seminorm to power $p_0$ for $1/p_0<\alpha<1/2$.
Embedding gives tightness in continuous paths. The total split
weights converge in probability and mean to $d^{b-1}/(b-1)!$,
hence are uniformly integrable. Consequently the integrated laws
identify every subsequential limit at independent uniform ordered
times, hence at all times by continuity. Thus $Z_Y\Rightarrow\sqrt V B$.

\subsection*{The two discarded ends}
In Mallows the following argument uses reflection.
The probability that any path at a stationary cut survives by descent
for $r'$ steps is $O(e^{-b'a r'})$. Indeed after $\lceil1/a\rceil$
steps the descendant count has bounded second moment. Before count
exit as in Lemma~\ref{lem:row}, its second moment $v$ drops by at
least $b'h^2v^{3/2}$ per step by the double hit and Jensen.
Exit errors are exponentially small by stationary moments and
Cauchy--Schwarz. Flag each survivor separately, obtaining summed
rows of bounded weighted norm by Cauchy--Schwarz. The positive
powers of $e^{b'a}K(0)$ sum at cost $O(1/a)$ for small $b'$ by
Neumann perturbation of the subcritical inverse. Average the last
$\lceil1/a\rceil$ terms using decreasing survival probabilities.

For Luce let $A_{r'}$ mean that some present path survives by
descent for $r'$ steps. Uniformly from state $\xi$,
\[
 \E_\xi[\one_{A_{r'}}V_0(m_{r'})]\le C e^{-b'ar'}V_0(m_0).
\]
Indeed take blocks of $4R_0+\lfloor1/a\rfloor+\lfloor s/a\rfloor$
steps. For $m_0>2R_0$ the entire expected weight ratio is $o(1)$
by the unmarked power estimate. Otherwise couple to a stationary
bag after $4R_0$ steps using cutoff $2R_0$. Track all paths then
present for $\lfloor1/a\rfloor$ steps. Their surviving count is
tight by Section~\ref{sec:probe}, so choose a cap $K$ with failure
probability below $1/8$. On the capped event mark each survivor
separately. Their bags retain regular domination as subprobabilities.
The chance any survives the last part is at most $K e^{-s}+o(1)$,
below $1/4$ for large fixed $s$. Excess weight above one costs
$o(1)$ by the same unmarked bound. The block therefore contracts
by at most $3/8+o(1)$. Iterate, bounding the remainder by ordinary
powers.

If the minimum precedes the first sample by more than $r'+1$ sites,
some path survives across the intervening gap. Restrict the entrance
history accordingly, costing $O(e^{-b'ar'/2})$ in weighted norm.
At $t=t_h-1/Y$ drop the exterior factors $z_0\le1$ before expanding
the positive interior weights. Two forced samples cost $O(a^2)$,
the middle sum $O(Y/a)$, and continuation without further selections
at most one. Untilting bounds this tail intensity by
$CaY e^{-t_hY-b'ar'/2}$. For Mallows reflect for the other end.
For Luce a long right gap forces $A_{r'}$ just after the second
sample. Use the forward bound there as a terminal column, dropping
remaining closure constraints. Both bounds divided by
\eqref{eq:tail} vanish for $ar'$ a sufficiently large multiple
of $\log Y$. Hence the scaled
omitted lengths are $O_{\Pr}(\log Y)$. Replacing the interior by
the span changes the discrepancy path by $o_{\Pr}(1)$ in sup norm,
including the change of grid since occupancy is bounded by one.
Its endpoint gives the span mark and subtracting the linear endpoint
and dividing by $-d_h$ gives the profile mark, as $y/Y\to1$.

\section{A window inside one cycle}\label{sec:window}
Write $\mathcal D=x(1-x)\partial^2-x\partial$,
$\langle f,g\rangle=\int_0^1 fg\,\dd x/x$. A local piece with
duration mesh $a$ and tilt $v$ on occupied mass has discounted factor
$J_h(v,s)=A(t_h+v,-s)^{-1}$. For small real $v$ and large fixed $s$
it is bounded by geometric summation. For bounded input rows
(admissible in Luce) with
coefficientwise limiting count series $P_*$ the output series is
\[
 Q=(s-\mathcal D-(\lambda+v)x)^{-1}P_* .
\]
Indeed the residual is $O(a)$ before scaling, so the model's signed-row lemma
gives this equation with $Q(0)=0$ and zero flux at one. A subsequence
of vanishing norm is handled by finite tests in Mallows and the
telescope in Luce. Each Luce output remains admissible by bounded
residual, so the calculation may be repeated. Uniqueness follows
by taking the inner product with the conjugate for $s>\lambda+|v|$.
This argument iterates. It also bounds the discrete inverses on
each fixed frequency segment for the \emph{same} discount: a failure
would produce a nonzero homogeneous solution with an imaginary
addition to the potential, excluded by the real part of the energy.

If a bounded row (admissible in Luce) with limit $Q$ projects to $b_h^*\nu_h$, then
$b_h^*\to\langle F,Q\rangle/Z$. In fact its complementary part is
a bounded row times $A(t_h,0)$, by multiplying the constant Laurent
identity for $A^{-1}A$ on the left by $I-\Pi_h$. The bounded row
then has limiting equation $-(\mathcal D+\lambda x)W_*=Q-b^*F$.
The residual is admissible in Luce since $\nu_h$ is. Testing against $F$ proves the assertion.

The diffusion with generator $\mathcal D$ is absorbed at zero and
cannot hit one from inside, since its scale derivative is $1/(1-x)$.
Stopped It\^o calculus followed by exhaustion and discount identifies
the displayed resolvent with the time integral of its semigroup
weighted by $\exp(\int_0^t(\lambda+v)X_r\dd r-st)$.
At zero the solution vanishes. The same argument for $F$ on finite
times gives the mean-one weight
$e^{\lambda\int_0^t X_r\dd r}F(X_t)/F(X_0)$.
The resulting conservative process has the generator of
Theorem~\ref{th:local}. Symmetry for $\dd x/x$ follows by parts
on compact killed intervals and exhaustion. Thus the transformed
process is stationary when started with $F^2/(Zx)$. In particular
a string of local factors between two projections has limiting scalar
\[
 \int_{\mathbb R_+^k}e^{-\sum s_i t_i}
 \E_{\rm stat}\exp\left(\sum_i v_i\int_{T_{i-1}}^{T_i}X_r\dd r\right)
 \dd\mathbf t,\qquad T_i=\sum_{j\le i}t_j .
\]
Indeed start the limiting series at $F$ and pair back against $F/Z$.
Symmetry reverses the order of the successive resolvents to restore
chronological order for backward operators.

For the growing window the mesh is $a/w$. Its factor is
\[
 \frac1w A(t_h-d_h\theta/\sqrt w,\theta/\sqrt w-s/w)^{-1}
 =\frac{\Pi_h}{s-V\theta^2/(2d)}+o(1)
\]
in norm by \eqref{eq:move} for sufficiently large $s$.
This is the duration transform for independent Gaussian increments
of variance rate $V/d$. In both cases shifting the base $t_h$ by
$O(1/Y)$ has vanishing effect for $w=o(Y)$, using the resolvent
identity in the fixed case.

\subsection*{From averages to one realization}
\begin{lemma}
Let $\eta_n$ be random probability measures on $C[0,T]$ and $\eta$
a fixed law there. Assume their means are tight. For $b=1,2$ sample
$b$ paths conditionally independently from $\eta_n$. In each path
sample any fixed positive number of independent uniform times, sorting
them in that path. Suppose the joint laws of the sorted times and
the values there converge to those obtained from independent paths
of law $\eta$ with independent times. Then $\eta_n\to\eta$ weakly
in probability.
\end{lemma}
\begin{proof}
The unconditional joint path laws are tight by their marginals.
Along a convergent subsequence attach independent times and apply
continuity of evaluation. For any bounded continuous test of the
values the resulting conditional expectation under the subsequential
limit is a continuous function of the time tuple, by dominated
convergence. Its integrals against all continuous functions of the
times agree with those of the proposed limit. Sorted uniform times
have full support on each closed ordered simplex, so the functions
agree everywhere, including the boundary. This identifies all
finite-dimensional laws, hence the path laws. For each bounded
continuous $f$, the cases $b=1,2$ now imply
$\E(\eta_n f-\eta f)^2\to0$. A countable convergence-determining
class and almost sure subsequence extraction finish the proof.
\end{proof}
Insert $b=1,2$ ordered disjoint windows between the forced endpoints,
each a string of local pieces. Weight each start by $a/Y$ and
sum over durations with the indicated mesh. In \eqref{eq:split}
use $b+1$ exterior inverses alternating with the strings and overall
factor $(pz/a)^2Y^{-b}$. At $t=t_h-1/Y+i\eta/Y$ divide by $Y$.
The limit is
$\lambda d^b(1-i\eta)^{-b-1}$ times the product of the local scalars.
On $|\eta|\le KY$ this is dominated in modulus before passage to the
limit by $C_K(1+|\eta|)^{-b-1}$: the exterior poles give decay,
the local factors are bounded by the energy argument or the displaced
pole with positive slack of order $1/w$. Fourier inversion and
untilting as above therefore leave $d^b/b!$ times the product.
Varying the discounts in a neighborhood of large values and the
tilts near zero determines the joint finite measures of durations
and increments by Laplace uniqueness. Discount can be removed
on compact duration boxes since the limiting times have densities.

For prescribed durations occupying $m_*$ sites in total, the placement
weight is
$(a/Y)^b\binom{r-m_*+b}b\one_{m_*\le r}$.
It tends to $d^b/b!$ uniformly on compact boxes in probability,
dominated by the uniformly integrable zero-duration weight.
Overruns, ties and overlaps cost $O((1+m_*)/(r+1))$ of independent
starts. Summing both orders for two starts thus gives independent
limiting paths in the integrated finite-dimensional tests. Rounding
durations changes increments by $O_k(a)$ or $O_k(a/\sqrt w)$.

For fixed windows tightness is automatic by the Lipschitz bound.
For growing windows use a single piece with duration $t\le2\delta$,
$1/w\le\delta\le1$. Tilt its discrepancy by $\pm\theta/\sqrt\delta$
and discount at $\kappa/\delta$. As in the three-piece estimate,
the pole slack is at least $c_0/(w\delta)$, so the local factor
costs $O(\delta)$ on a small frequency interval. The two outer
poles and unit-bin majorant bound the integrated exponential moment
by $C\delta$. Hence the integrated $p_0$th increment moment is
$O(\delta^{1+p_0/2})$. To use this for two observation times, round
both down and shift the origin by the first time. This injects valid
starts into placements of the increment, with start weight at most
$Ca/Y$ on the good event of the preceding section. Restrict origins
to those fitting the full observation interval, losing $o(1)$
probability. Interpolation costs $O(a/\sqrt w)$ and below $1/w$
use the $O(\sqrt w)$ Lipschitz bound. The same dyadic embedding
argument gives tightness. Continuity now identifies the limits at
every fixed collection of times.

One and two independent origins give the mean and second moment
of each empirical test, so its variance tends to zero. A countable
determining class gives weak convergence in probability. Restoring
the discarded ends changes at most $O_{\Pr}((\log Y+wT+1)/Y)$ of
the origins (use $w=1$ for fixed windows). For a bounded Lipschitz
path test, weighting by occupancy at the origin can be replaced
by weighting by $C(\epsilon)/\epsilon$ with error
$O(\epsilon+\epsilon/(aS))$ by translating the origin. Pass to
the limit first, then let $\epsilon\downarrow0$. This biases by
$X_0$ with normalizer $1/d$, giving $F^2/N$ as claimed.

\section{A local explanation of the Gaussian variance}
Let $X$ be the stationary diffusion of Theorem 1.2. Write $F$ for
the positive Bessel eigenfunction, $W$ for its response to a tilt by
elapsed time, and $\mu(\dd x)=F^2\dd x/(Zx)$ as in Section 1.
The following identity relates the variance of the span to the
time correlations measured inside a cycle.
\begin{theorem}
For $g=W/F$ and $d=Z/N$,
\[
 \frac Vd=2\int_0^1 x(1-x)g'(x)^2\,\mu(\dd x)
 =2d^2\int_0^\infty\operatorname{Cov}_\mu(X_0,X_t)\,\dd t .
\]
In particular the stationary variance of
$\int_0^T(1-dX_t)\,\dd t$ divided by $T$ tends to $V/d$.
\end{theorem}
\begin{proof}
The generator $\mathcal L$ is in divergence form with speed
density $F^2/(Zx)$ and energy weight $(1-x)F^2/Z$. Substitution
in the equation for $W$ gives
\[
 ((1-x)F^2g')'=(d-1/x)F^2,\qquad \mathcal Lg=dx-1.
\]
Here $dx$ in the last expression denotes the product of $d$ and $x$.
The zero of $F$ at zero is simple and $W$ is analytic there by
the differentiated normalized solution in Section~\ref{sec:pole}. At one both
functions have bounded first derivative by the flux equation.
Thus $g,g'$ are bounded, both boundary terms vanish, and integration
by parts gives the first equality since $Z=dN$.
With $f(x)=1-dx$ this reads $2\langle f,g\rangle_\mu=V/d$.

For the time integral let $P_t$ be the symmetric Markov semigroup
of Section~\ref{sec:window}. Stopped It\^o calculus and bounded convergence give
$g-P_Tg=\int_0^T P_t f\,\dd t$ in $L^2(\mu)$, using the conservative
transformed process. Thus $g$ belongs to the generator domain and
$f=-\mathcal Lg$. By the spectral theorem the measure of $g$
for $-\mathcal L$ is supported on $[0,\infty)$ and
$\langle f,P_T g\rangle_\mu$ integrates $r e^{-Tr}$ against it.
This tends to zero by dominated convergence, including any atom
at zero. Hence
\[
 \int_0^\infty\langle f,P_t f\rangle_\mu\,\dd t
 =\langle f,g\rangle_\mu .
\]
The integrand is $\|P_{t/2}f\|_2^2$ and is also $d^2$ times the
covariance in the assertion. Stationarity gives the variance
formula by integrating twice and letting $T$ increase.
\end{proof}
The span contains asymptotically $d$ units of spatial time per unit
of occupied mass. Multiplication by $d$ therefore converts the local
variance rate $V/d$ to the span parameter $V$. The bridge in
Theorem 1.1 removes the fluctuation of the endpoint. This identity
explains the constants. The joint limit with growing observation
time still uses the uniform estimates of Sections~\ref{sec:bridge} and~\ref{sec:window}.

\section{From stationary intensity to a finite permutation}\label{sec:finite}
A fixed site's cycle radius exceeds $r$ with probability at most
$Ce^{-b'ar}$. For Luce use the stated finite bound, passing to
the stationary line at fixed $h$ by translation into the bulk
and truncation at returns. For Mallows on the stationary line
the right tail follows from
the old-path survival estimate and the left by reflection. For finite
permutations the step probabilities of old ends are $p_i/(1-q^{n-m'})$
by the return formula, and each null probability is at most $q^m$.
Above $hm=2$ the mean count drift is at most $2e^{-2}-1$.
Below it a specified open path closes with probability at least
$e^{-4}h^2/4$. Thus $e^{\epsilon h^2m}$ contracts in expectation
by a factor $1-b'h^2$ when multiplied by survival, for small
$\epsilon>0$ by Taylor expansion. Without survival the same estimate
holds with additive $Ch^2$, giving bounded initial expectation at
any tag. This proves the finite bound.

At depth $2H_0$ in a reranked interval the tag's cycle changes
with probability at most $Ce^{-b'aH_0}$. Its restricted cycle stays
in the interval trimmed by $H_0$ except at this cost. On the trim
all images agree unless there is an inversion to the exterior.
For Luce use the label-to-rank map and the clock bound $q^r$.
For Mallows at distance $r$ an inversion costs at most
$2e^{-hr/2}$ by the
truncated geometric rank of the next image and reflection. Summing
over at most $2r$ pairs gives $Ch^{-2}e^{-hH_0/4}$, absorbed for
$H_0>h^{-2}$ and replaced by one otherwise. Pass to the stationary
line by finite brackets.

Use $K_*=\lfloor L^{7/8}\rfloor$ intervals of nearly equal size and
$H_0=\lceil A_0\log L/a\rceil$ with large $A_0$. Put
$k=\lceil(\log L+x_0)/(at_h)\rceil$. Count each qualifying cycle
by summing $1/\ell$ over its labels. The expected stationary tag
weight is $O(a/L)$ by \eqref{eq:tail}. The boundary strips have
total expected weight $O(K_* H_0 a/L)=o(1)$. Interior mismatches
or cycles escaping their blocks cost $O(ne^{-b'aH_0}/k)=o(1)$.
For independent rerankings use only interior tags at first.
A qualifying restricted cycle missed there must either lie in a
strip or pay boundary weight. To bound the latter directly, use
the mismatch estimate at each depth $r$ against stationary tags,
costing $O(K_*/(ak))$ if used at all boundaries, which need not
vanish. We therefore use independence only for detecting interior
hits, as follows.

For each block record a single representative from cycles meeting
the interior, requiring at least half their labels there, and record
nothing if none qualify. Break ties by smallest minimum label. Apply the same rule to the stationary
permutation. Any disagreement on a qualifying cycle costs at least
$k/2$ mismatched interior labels. The sum of disagreement probabilities
is thus $o(1)$. On the stationary side, contained qualifying cycles
failing the half-interior test cost at most twice the strip weight.
If several contained cycles pass, charge the extra ones to the
second factorial count below. If a crossing cycle wins instead,
charge one further loss to that crossing representative.
Qualifying cycles crossing a boundary with half their labels in
one interior cost at most twice the interior escape weight.
The sum of second factorial moments of wholly contained counts
is by \eqref{eq:two} at most
$O(L^{9/8-2s/t_h})=o(1)$. Thus independent representatives have
the required summed test means and vanishing maximum hit probability.
Locations may be replaced by block centers for contained cycles.
Stationarity gives the spatial Riemann sum, \eqref{eq:tail} gives
the height tail, and the same conditional mark limit at every
lower threshold gives independence from height by subtraction.
The product of independent Laplace functionals gives the asserted
Poisson law. Finally rerank the whole interval once: summed tag
mismatch weight is $O(1/(ak))=o(1)$ by the depth bound. These
comparisons apply to arbitrary bounded intrinsic marks, hence also
to the indicators of failure of the empirical laws, proving both
theorems. Lowering $x_0$ gives the corresponding longest-cycle laws.

\section{Where continuum centering breaks down}\label{sec:cubic}
The preceding argument needs no expansion beyond $t_h\to\lambda$.
Here we discuss only Mallows and make a further assumption.

\begin{corollary}
Under the Mallows hypotheses of Theorem~\ref{th:main}, assume also
the pole expansion $\log R=c\lambda h^2+\gamma h^3+o(h^3)$
with $\gamma<0$. If $h\log L\to t<\infty$, then
$\lambda a M_n-\log L$ has a standard Gumbel limit shifted by
$-\gamma t/(c\lambda)$. If $h\log L\to\infty$ the statistic escapes
to positive infinity in probability.
\end{corollary}
\begin{proof}
Multiply the exact centered statistic by $\lambda/t_h$ and add
$(\lambda/t_h-1)\log L$. The multiplier minus one is asymptotic
to $-\gamma h/(c\lambda)$.
\end{proof}
The expansion and the sign of $\gamma$ are assumptions of the
corollary. Theorems~\ref{th:main} and~\ref{th:local} use the moving
pole itself.
\section*{A note on process}
Learned Response Labs is a research collaboration between the author
and AI systems. Adam Guetz directed this research. OpenAI Codex and
Anthropic Claude Code helped develop and check the arguments. Review
included checks within the same model family and across families.
Some reviewers had worked on earlier versions. The present revision
used OpenAI Codex. The finite checks
do not verify the asymptotic estimates. The results are proof
candidates pending external mathematical review.

\end{document}